\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.93in,centering,headsep=16pt,footskip=30pt]{geometry}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\definecolor{linkblue}{HTML}{214865}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  pdftitle={Low-rank approximation of diagonal tensors modulo powers of two},
  pdfauthor={},pdfsubject={Tensor rank and dyadic approximation},
  pdfkeywords={diagonal tensors, symmetric rank, modular approximation, number fields}]{hyperref}
\usepackage{bookmark}
\usepackage{fancyhdr}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\nn}[1]{\left\lVert #1\right\rVert}
\newcommand{\F}[1]{\nn{#1}_{\mathrm F}}
\newcommand{\op}[1]{\nn{#1}_{\mathrm{op}}}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\price}{\mathcal P}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\diag}{diag}
\title{\vspace{-2.3em}\bfseries\LARGE Low-rank approximation of diagonal tensors\\[2pt]
  modulo powers of two\thanks{Zian Zhan directed the project and used
  OpenAI's GPT to develop and review the proofs. GPT drafted the
  manuscript and wrote the accompanying Lean and Python code.
  Anthropic's Claude independently checked Sections~\ref{sec:lower}--\ref{sec:price}
  of an earlier draft, reran the computations and revised the
  comparison with earlier work. GPT reviewed the revisions and
  added the estimate in Remark~\ref{rem:size}. No human has checked
  and understood the mathematics.}}
\author{}
\date{\vspace{-2em}\small 15 December 2026}
\begin{document}
\maketitle
\vspace{-0.8em}
\begin{abstract}
We approximate the order-$m$ diagonal tensor with $N$ unit entries by a
tensor of complex CP rank at most $r$ and denominator dividing $2^d$, allowing an arbitrary
entrywise multiple of $2^q$ as a correction. For fixed $m\ge 2$, $r=o(N)$
and $q/\log_2(N/r)\to\infty$, the minimum squared relative Frobenius
error is
\[
  \left(1-\frac rN\left(1+\frac dq\right)\right)_+ + o(1).
\]
The law also holds for sums of at most $r$ symmetric powers of
integer vectors with disjoint supports and scalar coefficients in $2^{-d}\mathbb Z$. For a single
prescribed unfolding in any order, the law follows from known matrix
bounds. We use the matrix lower bound after a sign contraction. For
the upper bound we extend Pullagurla's two-label construction to a
block of $K$ labels using a totally real field of degree $K$. One
modular root makes the trace of a product factor modulo $2^{q+d}$,
while rounding in the real embeddings makes the same trace
approximate the diagonal.
\end{abstract}

\section{The approximation problem}\label{sec:intro}

A rank-one matrix can approximate a large identity matrix if we may
discard multiples of a large integer. Indeed, set $D=2^q$ and
$A_{ij}=D^{i-j}$ for $1\le i,j\le N$, as in \cite{ATG,Nilsson}. The diagonal
is exact, the entries below it are multiples of $D$, and those above
it have absolute value at most $D^{-1}$. The largest denominator is
$D^{N-1}$. This construction uses two different vectors. Can the same
denominator scale suffice when all factors must use the same vector,
even for tensors with three or more factors? For two labels
Pullagurla \cite{PullagurlaRank} showed that it can, up to terms of
lower order. We construct a single symmetric power for any
number of labels and give explicit bounds on the required precision.

Let $e_1,\ldots,e_N$ be the standard basis of $\R^N$. Write
\[
  Y_N=\sum_{i=1}^N e_i^{\otimes m}\in(\R^N)^{\otimes m},
  \qquad \F{Y_N}=\sqrt N.
\]
For integers $m\ge2$, $1\le r\le N$, $q\ge1$ and $d\ge0$, define
\begin{equation}\label{eq:problem}
 E_N=\inf_{R,G}\frac{\F{Y_N-R-G}}{\sqrt N},\qquad
 2^dR,\ 2^{-q}G\ \text{integral},\qquad
 \rank_{\mathrm{CP},\C} R\le r .
\end{equation}
Integrality is entrywise in the given basis. The complex CP rank is
the least number of simple tensors over $\C$ whose sum is $R$.
We impose no bound on the size of $G$. In particular, even very large
entries of $R$ can be useful. The infimum is attained since the possible sums form a nonempty
subset of the grid with spacing $2^{-d}$.

Put $K_0=N/r$, $\Gamma=(1+d/q)/K_0$ and $x_+=\max(x,0)$.
All logarithms are to base two unless written $\ln$.

\begin{theorem}[Error law]\label{thm:law}
Fix $m\ge2$. Let $N\to\infty$, $r=o(N)$ and $q/\log K_0\to\infty$.
For every choice of the nonnegative integers $d$,
\begin{equation}\label{eq:law}
                    E_N^2=(1-\Gamma)_+ +o(1).
\end{equation}
The conclusion also holds under either of the following replacements
of the rank condition in~\eqref{eq:problem}.
\begin{enumerate}
\item We impose the rank bound $r$ on just one prescribed matrix unfolding.
\item We require
$R=2^{-d}\sum_{\alpha=1}^r a_\alpha v_\alpha^{\otimes m}$,
where $a_\alpha\in\Z$, $v_\alpha\in\Z^N$, and the supports of the
vectors are pairwise disjoint.
\end{enumerate}
In all three models, errors tending to zero along the entire sequence
are possible exactly when $\liminf_{N\to\infty}\Gamma\ge1$.
\end{theorem}

Thus for $d/q$ asymptotic to $\alpha N/r$ with $0<\alpha<1$, the
optimal relative error approaches $\sqrt{1-\alpha}$. At the endpoint
$\alpha=1$, the error tends to zero. The estimate is uniform in $d$,
so $\Gamma$ need not have a limit.

The single-unfolding case in every order and the CP case for $m=2$
follow from earlier matrix results. Our contribution is the upper
bound for CP rank when $m\ge3$ and for disjoint symmetric powers
when $m\ge2$, in the regime $r=o(N)$. Section~\ref{sec:earlier}
explains the relation to previous two-label constructions.

\subsection{Finite bounds and proof strategy}

For integers $K\ge2$ define
\begin{equation}\label{eq:margin}
 H_K=15K^3,\qquad
 b_m(K)=\left\lceil\log\big(1800 K^3 H_K^m\big)\right\rceil,\qquad
 B_m=2^{m+1}-1 .
\end{equation}
The logarithmic term in the next estimate is the extra precision
used to control all real embeddings simultaneously.

\begin{theorem}[Finite bounds]\label{thm:finite}
For $K_0\ge2$, put $b_0=b_m(\lceil K_0\rceil)$. Each of the three
models in Theorem~\ref{thm:law} satisfies
\begin{equation}\label{eq:finite}
 (1-\Gamma)_+-\frac{1}{4(q\ln 2)^2}
 \ \le\ E_N^2\ \le\
 (1-\Gamma)_++\frac{b_0}{q}+\frac{1+B_m^2}{K_0}.
\end{equation}
\end{theorem}

The lower bound applies to the unfolding model. A contraction with
independent signs preserves mean squared error and reduces the problem
to a matrix minor. The matrix step is the minor argument of
\cite[Theorem~2.1]{ATG}. For the upper bound, one symmetric power will
approximate $K$ diagonal entries whenever
\[
                        d\ge (K-1)q+K b_m(K).
\]
To obtain it, we represent a tensor by a trace. A modular root singles
out one direction in a quotient of an order in a number field.
Multiplication on that direction is scalar, which produces a symmetric
power after reduction. The central issue is to choose a representative
small enough at every real embedding to allow a second rounding
step. Sections~\ref{sec:order}--\ref{sec:block} carry out this construction.

\subsection{Relation to earlier work}\label{sec:earlier}

The high-precision lower bound and the matrix example in \cite{ATG}
motivate the denominator budget in~\eqref{eq:problem}. That work also
treats shared labels and simultaneous approximation at finite and
infinite places. Here a single index is shared among all modes, and
the divisible correction is unrestricted in real norm. We ask for
the error at a given finite rank and denominator.

\smallskip\noindent
\emph{The lower bound.}
For $Z=0$ the estimate of Section~\ref{sec:lower} is a form of
results that are already available. Theorem~2.1 of \cite{ATG} bounds
the rank of a flattening under a norm error and a divisible error.
Applied to the prescribed unfolding of $Y_N$, which has rank $N$, it
gives
\[
 \Gamma\ \ge\ (1-\eps^2)
 \left(1-\frac1q\log\Big(1+\frac{\eps}{\sqrt{1-\eps^2}}\Big)\right)
\]
for every decomposition $Y_N=R+G+L$ in the unfolding model with
$\eps=\F L/\sqrt N<1$. Its proof bounds a nonzero minor below by
divisibility and above by singular values, and we follow the same
plan. For matrices, Nilsson \cite[Lemma~4 and Theorem~2]{Nilsson}
fixes a rank budget $R$ and a denominator $a$. Using divisibility in
row expansions of characteristic coefficients, that paper proves
$n(1-\eps^2)\le\kappa R$ for approximations of $I_n$ modulo $M$, where
$\kappa=\ln(Ma)/c$ and $c=\ln M+O(1/\ln M)$. For $M=2^q$ and $a=2^d$ this
reads $1-\eps^2\le\Gamma(1+O(q^{-2}))$. It is the case $m=2$ of the
lower bound in Theorem~\ref{thm:finite}, up to the form of the
correction. The preprint \cite{TwoError} and Feng
\cite[Section~4.3]{Feng} sharpen \cite[Theorem~2.1]{ATG} by
projecting onto the column or row space of the perturbed block, a
step we also use. Proposition~\ref{prop:minor}
adds an integral summand of prescribed rank, which
Section~\ref{sec:price} needs, and states the correction as the
additive term in~\eqref{eq:rank}. The fixed basis lets us select a
single minor and charge integral and dyadic rows separately.

\smallskip\noindent
\emph{The upper bound.}
For $m=2$ the CP and unfolding models need no new construction. Put
$K=\min\{\lfloor K_0\rfloor,\,1+\lfloor d/q\rfloor\}$. On each of $r$
disjoint sets of $K$ coordinates let $R$ be the rank-one matrix
$(D^{i-j})$ from the beginning of this section and let $G$ be the
negative of its strictly lower triangular part. The squared error on
each set is at most $K/(4^q-1)$, and therefore
\[
 E_N^2\ \le\ (1-\Gamma)_++\frac1{K_0}+\frac1{4^q-1}\qquad(m=2,\ \text{CP rank}).
\]
This assembly of blocks appears in \cite[Section~5]{Nilsson} and in
\cite[Section~15.3]{Feng}, and Feng observes that it meets the lower
bound as $q$ grows. For an identity matrix of fixed size,
\cite[Section~7]{Nilsson} determines the limit of the optimal error
for every rank budget when the denominator and the modulus tend to
infinity at a prescribed relative scale.
Pullagurla \cite{Pullagurla} studies the least rank $R(n,b,q,\eps)$
of a matrix $Z$ with $2^bZ$ integral in $I_n=Z+G+E$, where $G$ is
divisible by $2^q$ and $\F E\le\eps\sqrt n$. That paper determines
$R$ in a window of errors and proves
$R/n\to(1-\eps^2)/(1+\lambda)$ for fixed $0<\eps<1$ as
$n,q\to\infty$ with $b/q\to\lambda\in[0,\infty)$. This is the relation $\eps^2=1-\Gamma$
in the range where the rank is proportional to $n$ and $d/q$ is
bounded. Here $r=o(N)$, and $d/q$ is unbounded whenever $\Gamma$
stays away from zero.

\smallskip\noindent
\emph{A single unfolding.}
For any $m$, the mode-$p$ unfolding of $Y_N$ is $I_N$ with zero
columns appended, up to a permutation of columns. Indeed, its
nonzero columns correspond to tuples $(j,\ldots,j)$. Restricting a
decomposition to these columns preserves the grid conditions and
cannot increase rank or error. Conversely, extending a matrix
decomposition by zero columns preserves both rank and error. Thus
the two optima agree even at finite $N$ (see also \cite{Pullagurla}).
This extension need not preserve a bound on CP rank for $m\ge3$.

\smallskip\noindent
\emph{Tensors of order at least three.}
The case of two labels is due to Pullagurla. For every order $m\ge3$
and every $\eps>0$, \cite[Theorem~1a]{PullagurlaRank} gives
infinitely many pairs $(d,q)$ with $d/q$ arbitrarily close to one and
a symmetric power $2^{-d}W_0(1,\alpha)^{\otimes m}$ within relative
error $\eps$ of $Y_2$ modulo $2^q$. The same theorem shows that $d>q$
is necessary when $\eps\le1/4$, and that $d\ge(m-1)q$ is necessary
under the same error bound when all factor entries are signed powers
of two. In our notation the unscaled residues in that construction
are represented by traces
$W_k=\tr(\gamma x^k)$ of elements of a real quadratic field, $\alpha$
is a root modulo $2^{q+d}$ of the minimal polynomial of $x$, and a
unit together with Kronecker's theorem balances the two real
embeddings. A second paper \cite[Theorems~6 and~7]{PullagurlaCuts}
gives an explicit rank-one family with $d/q=m/2$, which is not
symmetric, and a lower bound for the maximum entrywise error of a
rank-one approximant of $Y_2$. Direct sums of such blocks give CP
rank at most $\lceil N/2\rceil$ for $Y_N$
\cite[Theorem~1b]{PullagurlaRank}. In the notation of
Theorem~\ref{thm:law}, the symmetric construction for even $N$
has $K_0=2$ and allows $\Gamma$ arbitrarily close to one from above.

Our main contribution is Theorem~\ref{thm:block}, which extends this
from two labels to $K$. A single symmetric power approximates $K$
diagonal entries of a tensor of any order, with denominator exponent
$(K-1)q+O_m(K\log K)$. The trace of a product, the modular root and
the resulting symmetric power have the same form as in
\cite{PullagurlaRank}. The field now has degree $K$, and we need no estimates on units. A small representative comes from a counting argument in an
explicit order and is followed by two rounding steps. The construction
therefore applies to every pair $(d,q)$ satisfying~\eqref{eq:budget}.
The error bound $B_m/K$ suffices as $K$ grows. For fixed $K$,
Remark~\ref{rem:size} gives arbitrarily small error by increasing the
excess $d-(K-1)q$. The number field argument of \cite{ATG} also
takes the field trace of a scalar multiple of a tensor power, with
the multiplier supplied by a covering lemma at all places. Here we
use a single finite place.

\section{The lower bound by contraction and minors}\label{sec:lower}

We allow an additional integral tensor $Z$ for the application in
Section~\ref{sec:price}. For $Z=0$ the resulting bound is a form of
\cite[Theorem~2.1]{ATG} and, for matrices, of
\cite[Theorem~2]{Nilsson}, as discussed in Section~\ref{sec:earlier}. Write
\begin{equation}\label{eq:decomp}
 Y_N=Z+R+G+L,\qquad
 Z,\ 2^dR,\ 2^{-q}G\ \text{integral},\qquad
 \eps=\F{L}/\sqrt N.
\end{equation}
The unfolding in mode $p$ is the matrix with the $p$th index as row
index and the tuple of remaining indices as column index.

\begin{lemma}[Two retained modes]\label{lem:signs}
Suppose the unfolding of $R$ in mode $p$ has rank at most $r$. For
each $h\ne p$ there are sign contractions in the other modes and a
diagonal sign change in mode $p$ giving
\[
 I_N=Z'+R'+G'+L',\qquad
 \rank R'\le r,\qquad \F{L'}^2\le N\eps^2 .
\]
The integrality conditions on the first three terms are preserved.
\end{lemma}
\begin{proof}
Contract each discarded mode against a vector of independent uniform
signs, using independent vectors in different modes. For a fixed pair
of retained indices, products of signs indexed by distinct discarded
tuples are orthogonal in expectation. Summing over the pair shows that
the expected squared Frobenius norm of the contracted $L$ is $\F L^2$.
Fix signs for which this squared norm is at most its mean. The contracted diagonal has
entries $\pm1$ on the diagonal, so a row sign change gives $I_N$.
These operations use integers. On $R$ the contraction amounts to
right multiplication of the prescribed unfolding, followed by the
row sign change. For $m=2$ the empty product of signs is one.
\end{proof}

\begin{prop}[Rank of the integral summand]\label{prop:minor}
For the contraction in Lemma~\ref{lem:signs}, let $a=\rank Z'$. Then
\begin{equation}\label{eq:rank}
       \eps^2\ \ge\
       1-\frac aN-\Gamma-\frac{1}{4(q\ln 2)^2}.
\end{equation}
\end{prop}
\begin{proof}
Set $B=I_N-L'$, $s=\rank B$ and $t=a+(1+d/q)r$.
If $s=0$, then $\eps^2\ge1$. Otherwise choose a nonzero minor of
order $s$, with determinant $\delta$. Expand its rows using
$B=Z'+R'+G'$. A nonzero term using $j$ rows of $Z'$ and $k$ rows
of $R'$ must have $j\le a$ and $k\le r$. Its determinant lies in
$2^{q(s-j-k)-dk}\Z$, and
\[
      q(s-j-k)-dk\ \ge\ q(s-a)-(q+d)r=q(s-t).
\]
The last exponent is an integer, possibly negative. Every term belongs
to the same additive subgroup $2^{q(s-t)}\Z$. Since $\delta\ne0$,
the arithmetic--geometric mean inequality for the squared singular
values of the minor gives
\begin{equation}\label{eq:minor}
 2^{q(s-t)}\le |\delta|\le \left(\F B/\sqrt s\right)^s .
\end{equation}

Let $\Pi$ be the orthogonal projection onto the column space of $B$.
The columns of $I_N-\Pi$ and $\Pi-B$ are in orthogonal subspaces.
Using $\F{\Pi}=\sqrt s$ and~\eqref{eq:minor} yields
\begin{align*}
 N\eps^2 &\ge \F{I_N-B}^2
       =N-s+\F{\Pi-B}^2 \\
 &\ge N-s+s\left(2^{q(s-t)/s}-1\right)_+^2 .
\end{align*}
For $s\le t$ this is at least $N-t$. For $s>t$ write $u=s-t$.
Since $2^x-1\ge x\ln2$, the last line is at least
\[
 N-t-u+(q\ln 2)^2 u^2/s
 \ \ge\ N-t-\frac{s}{4(q\ln 2)^2}.
\]
Use $s\le N$ and divide by $N$.
\end{proof}

With $Z=0$, nonnegativity and~\eqref{eq:rank} prove the lower bound
in Theorem~\ref{thm:finite}.

\section{A totally real order and a modular root}\label{sec:order}

Fix an integer $K\ge2$. Our aim is to approximate $Y_K$ by a single
symmetric power modulo $2^q$. We first construct a ring in which
multiplication has a particularly simple action on a cyclic subgroup
modulo $M=2^{q+d}$.

\subsection{A polynomial for every degree}

Define the rescaled Chebyshev polynomials by
\[
 C_0=2,\quad C_1=X,\quad C_{j+1}=XC_j-C_{j-1}\quad(j\ge1).
\]
For $j\ge1$, $C_j$ is monic of degree $j$, and
$C_j(2\cos t)=2\cos(jt)$. Set
\begin{equation}\label{eq:polynomial}
 P(X)=15C_K(X)+bX+2,\qquad
 b=\begin{cases}3&\text{if $K$ is even},\\0&\text{if $K$ is odd}.\end{cases}
\end{equation}

\begin{lemma}\label{lem:roots}
The polynomial $P$ is irreducible over $\Q$ and has $K$ distinct
roots in $(-2,2)$. For every integer $\ell\ge1$ it has an even
integer root modulo $2^\ell$.
\end{lemma}
\begin{proof}
At the successive points $2\cos(j\pi/K)$, $0\le j\le K$, the first
term in~\eqref{eq:polynomial} equals $30(-1)^j$ and the remaining
terms have absolute value at most $8$. The signs alternate. Each
of the $K$ intervening open intervals therefore contains a root.

The reciprocal polynomial $X^KP(1/X)$ is Eisenstein at $3$. Its
leading coefficient $P(0)$ is $2$ modulo $3$, every other coefficient
is a multiple of $3$, and its constant coefficient is $15$. This proves
irreducibility, since $P(0)\ne0$.

The recurrence gives $C_j(0)$ even for every $j$ and
$C_j'(0)\equiv j\pmod 2$. Thus $P(0)$ is even and $P'(0)$ is odd for
both parities of $K$. If $z$ is an even root modulo $2^\ell$, then
\[
 P(z+2^\ell)\equiv P(z)+2^\ell P'(z)\pmod {2^{\ell+1}} .
\]
Exactly one of $z$ and $z+2^\ell$ lifts the root to the next modulus.
Start with $z=0$ modulo two.
\end{proof}

\subsection{Integrality for a nonmonic polynomial}

Fix a root $\theta$ of $P$ and write $F=\Q(\theta)$. Let
$\sigma_1,\dots,\sigma_K$ be its real embeddings. Define
\begin{equation}\label{eq:order}
 A=\Z+\sum_{i=1}^{K-1}15\Z\theta^i,\qquad
 B_0=1,\qquad B_i=15C_i(\theta)\quad(1\le i<K).
\end{equation}

\begin{lemma}\label{lem:order}
The group $A$ is a subring of $F$ with basis
$B_0,\ldots,B_{K-1}$ as a $\Z$-module. The embedding matrix
$S=(\sigma_j(B_i))_{1\le j\le K,\,0\le i<K}$ is invertible and
$|S_{ji}|\le30$. The field trace $\tr=\tr_{F/\Q}$ maps $A$ into $\Z$.
\end{lemma}
\begin{proof}
First, for $0\le l\le 2K-2$, we claim that $15\theta^l$ has a
representative of degree less than $K$ with integral coefficients.
This is immediate for $l<K$. For $l\ge K$ the relation $P(\theta)=0$
gives
\[
 15\theta^l
   =-15\theta^{l-K}\big(C_K(\theta)-\theta^K\big)
     -b\theta^{l-K+1}-2\theta^{l-K}.
\]
The first term is an integral combination of $15\theta^h$ with $h<l$.
The last two exponents are at most $K-1$. Induction proves the claim.
An additional factor of $15$ now gives $225\theta^l\in A$. This
covers every product $(15\theta^i)(15\theta^j)$ in the proposed ring.

The change from $1,15\theta,\ldots,15\theta^{K-1}$ to the $B_i$ is
triangular over $\Z$ with diagonal entries one. The ordinary power
basis has an invertible Vandermonde matrix by Lemma~\ref{lem:roots}.
The bound on $S$ follows from the cosine identity. Finally,
multiplication by any element of $A$ has an integral matrix in this
basis, whose trace is its field trace.
\end{proof}

\subsection{A cyclic subgroup of the quotient ring}

Choose $z$ with $M\mid P(z)$ using Lemma~\ref{lem:roots}. For $x\in A$
let $f_x\in\Z[X]$ be its unique representative of degree less than $K$
and put $\nu(x)=f_x(z)$. The map $\nu$ is additive and extends to a
$\Q$-linear functional on $F$. We will use its values through the
following multiplication rule.

\begin{lemma}\label{lem:line}
The element
\begin{equation}\label{eq:generator}
 e=15\left.\frac{P(X)-P(z)}{X-z}\right|_{X=\theta}
\end{equation}
belongs to $A$, has additive order $M$ modulo $MA$, and satisfies
\begin{equation}\label{eq:eigen}
                          ex\equiv\nu(x)e\pmod{MA}
                          \qquad(x\in A).
\end{equation}
Consequently, the subgroup generated by $e$ in $A/MA$ is stable under
multiplication by every element of $A$.
\end{lemma}
\begin{proof}
The divided difference in~\eqref{eq:generator} has integral
coefficients, degree $K-1$ and leading coefficient $15$. The outer
factor of $15$ places $e$ in $A$, with last coordinate $15$ in the
basis~\eqref{eq:order}. This coordinate is a unit modulo $M$.

All nonconstant coefficients of $f_x$ are multiples of $15$, so
\[
 w=\left.\frac{f_x(X)-f_x(z)}{X-z}\right|_{X=\theta}\in A .
\]
The identity $e(\theta-z)=-15P(z)$ holds in $F$. Multiplying by $w$ gives
$ex-\nu(x)e=-15P(z)w\in MA$. This argument requires neither
$\theta\in A$ nor exact multiplicativity of $\nu$ over $\Z$.
\end{proof}

\section{Simultaneous control of the real embeddings}\label{sec:round}

We now choose a small nonzero representative of a class in the subgroup
of Lemma~\ref{lem:line} and vary it by multiplication inside $A$.
This keeps the modular property while allowing the real embeddings
to approach a common target.

\begin{lemma}[Small representative]\label{lem:small}
There exist $\lambda\in A\setminus\{0\}$ and $c\in\Z$ such that
\begin{equation}\label{eq:small}
 \lambda\equiv c e\pmod{MA},\qquad
 0<|\sigma_j(\lambda)|\le120K M^{1-1/K}\quad(1\le j\le K).
\end{equation}
\end{lemma}
\begin{proof}
Reduce the $K$ coordinates of $he$ in the basis~\eqref{eq:order}
to $[0,M)$, for $0\le h<M$. By Lemma~\ref{lem:line} these are $M$
distinct points. Divide each coordinate interval into
$J=\lfloor(M/2)^{1/K}\rfloor$ equal parts. Since $J^K<M$, two points
belong to the same box. Take the difference of their representatives
in $A$. This gives a nonzero $\lambda$ of the required residue class
with coordinates of absolute value at most $M/J$.
By Lemma~\ref{lem:order} every embedding has absolute value at most
$30KM/J$. Now $J\ge (M/2)^{1/K}/2$ gives~\eqref{eq:small}.
Every embedding of a field is injective, so none of the values vanishes.
\end{proof}

The exponent $1-1/K$ in this estimate is forced by divisibility.
Indeed, the multiplication matrix of $\lambda$ has columns representing
$\lambda B_i$. Subtracting $\nu(B_i)$ times the first column from
each column $i>0$ makes all those columns divisible by $M$.
Thus $M^{K-1}$ divides its nonzero determinant
$\prod_j\sigma_j(\lambda)$. In particular, some embedding has absolute
value at least $M^{1-1/K}$.

\begin{lemma}[Rounding]\label{lem:round}
Let $V$ be an invertible real $K\times K$ matrix. For any
$y\in\R^K$ there is $a\in\Z^K$ such that
\[
                \nn{Va-y}_\infty\le
                   \tfrac12\max_j\sum_i |V_{ji}|.
\]
\end{lemma}
\begin{proof}
Round each coordinate of $V^{-1}y$ to a nearest integer and multiply
the resulting error vector by $V$.
\end{proof}

The estimate uses only the entries of $V$. There is no size constraint
on $a$, which is important for the second application.

\begin{prop}[Two choices of elements]\label{prop:choices}
Write $H=H_K$ and assume
\begin{equation}\label{eq:budget}
                     d\ge (K-1)q+K b_m(K).
\end{equation}
There are $x_1,\ldots,x_K,\gamma\in A$ with $\gamma$ a multiple of
$\lambda$ in $A$ such that, for
\begin{equation}\label{eq:Uw}
 U_{ij}=H^{-1}\sigma_j(x_i),\qquad
 w_j=2^{-d}H^m\sigma_j(\gamma),
\end{equation}
one has
\[
              \op{U-I_K}\le K^{-1},\qquad
              \nn{w-\bOne}_\infty\le K^{-1}.
\]
\end{prop}
\begin{proof}
First apply Lemma~\ref{lem:round} with $V=S$ and $y=H e_i$ for each
$i$. Interpret the rounded coordinates in the basis~\eqref{eq:order}
as $x_i$. The embedding errors are at most $15K$. After division by
$H$ every entry of $U-I_K$ has absolute value at most $K^{-2}$.
Its Frobenius norm, hence also its operator norm, is at most $K^{-1}$.

Next use the invertible matrix
\[
             V=2^{-d}\diag\big(\sigma_j(\lambda)\big)_{j=1}^K S.
\]
By~\eqref{eq:small}, each entry has absolute value at most
$3600K\,2^{q-(d+q)/K}$. Round with target $H^{-m}\bOne$. If $u\in A$
has the resulting coordinates and $\gamma=\lambda u$, we obtain
\[
 \max_j |2^{-d}\sigma_j(\gamma)-H^{-m}|
 \le 1800K^2\,2^{q-(d+q)/K}
 \le 1800K^2\,2^{-b_m(K)}
 \le \frac{H^{-m}}{K}.
\]
The last two inequalities follow from~\eqref{eq:budget}
and~\eqref{eq:margin}, respectively.
\end{proof}

The second rounding explains the coefficient of $q$ in the denominator
budget. After scaling by $2^{-d}$ the natural size of the representative
in Lemma~\ref{lem:small} becomes
\[
            2^{-d}M^{1-1/K}=2^{((K-1)q-d)/K}.
\]
Taking $d=(K-1)q$ makes this factor one. The extra $K b_m(K)$ bits
reduce it to $2^{-b_m(K)}$, which absorbs the polynomial factors in
the rounding error.

\section{One symmetric power on a block}\label{sec:block}

\begin{theorem}[Single block]\label{thm:block}
Suppose $K\ge2$ and~\eqref{eq:budget} holds. There exist a nonzero
integer $a$, a nonzero vector $v\in\Z^K$ and an order-$m$ tensor $G$
with entries in $2^q\Z$ such that
\begin{equation}\label{eq:block}
 \frac{\F{Y_K-2^{-d}a v^{\otimes m}-G}}{\sqrt K}
 \le (1+1/K)^{m+1}-1\le B_m/K .
\end{equation}
\end{theorem}
\begin{proof}
Take the elements from Proposition~\ref{prop:choices} and form
\[
 T_{i_1\ldots i_m}
       =2^{-d}\tr\!\left(\gamma x_{i_1}\cdots x_{i_m}\right),\qquad
 a=\tr(\gamma),\qquad v_i=\nu(x_i).
\]
We verify both the residue and the size of this same tensor.

\smallskip\noindent
\emph{Modular factorization.}
By Lemma~\ref{lem:line}, $\gamma=\lambda u\equiv c\,\nu(u)e\bmod MA$.
Applying~\eqref{eq:eigen} successively, also for repeated indices, gives
\[
 \gamma x_{i_1}\cdots x_{i_m}
    \equiv \gamma \prod_{h=1}^m v_{i_h}\pmod{MA}.
\]
Since $\tr(A)\subseteq\Z$, applying the trace and dividing by $2^d$
shows that $G=T-2^{-d}a v^{\otimes m}$ is entrywise divisible by $2^q$.

Each $w_j$ is positive, so $a>0$. Also, $U$ is invertible because
$\op{U-I_K}<1$. Its rows show that the $x_i$ are linearly independent
over $\Q$ and hence form a basis of $F$. The linear functional $\nu$
has $\nu(1)=1$ and cannot vanish on every $x_i$. Thus the displayed
symmetric power has rank exactly one.

\smallskip\noindent
\emph{Real approximation.}
Let $Y_K(w)=\sum_j w_j e_j^{\otimes m}$. Summing over real embeddings
and using~\eqref{eq:Uw} gives the identity
\[
 T_{i_1\ldots i_m}=\sum_{j=1}^K w_j U_{i_1j}\cdots U_{i_mj},
 \qquad T=U^{\otimes m}Y_K(w).
\]
We have $\F{Y_K(w)-Y_K}\le\sqrt K/K$. Expanding the tensor power of
$I_K+(U-I_K)$ and using multiplicativity of the Euclidean operator
norm on tensor products gives
\[
 \op{U^{\otimes m}-I_K^{\otimes m}}
       \le(1+1/K)^m-1 .
\]
Consequently
\[
 \frac{\F{T-Y_K}}{\sqrt K}
 \le \frac{(1+1/K)^m}{K}+(1+1/K)^m-1
 = (1+1/K)^{m+1}-1 .
\]
In the binomial expansion every positive power of $1/K$ is at most
$1/K$, giving the last inequality of~\eqref{eq:block}.
\end{proof}

\begin{remark}[Reducing the coefficients]\label{rem:reduced}
One may replace $a$ and each $v_i$ by their residues in $[0,M)$.
Indeed, every numerator $a\prod_h v_{i_h}$ changes by a multiple of
$M$. The change in $2^{-d}a v^{\otimes m}$ can thus be absorbed into
$G$ without changing $T$. The resulting rank is at most one, which
suffices for the assembly below.
\end{remark}

\begin{remark}[Precision at fixed block size]\label{rem:size}
The first upper bound in~\eqref{eq:block} is about $0.706$ for
$K=7$ and $m=3$, while the witness in Appendix~\ref{sec:cert} has
relative error below $0.0148$ on those seven labels. The bound is
designed for growing $K$. To control the error at fixed $K$, take
any integer $J\ge K$ and set
\[
 H=15K^2J,\qquad b=\left\lceil\log(1800K^2JH^m)\right\rceil .
\]
Suppose $d\ge(K-1)q+Kb$. In Proposition~\ref{prop:choices} the
first rounding gives $\op{U-I_K}\le 15K^2/H=1/J$. The second gives
$\nn{w-\bOne}_\infty\le 1800K^2H^m2^{-b}\le1/J$.
Thus $U$ is still invertible and the weights are positive. The
modular factorization is unchanged, and the same norm calculation
bounds the relative error by $(1+1/J)^{m+1}-1$. Taking $J=K$
recovers~\eqref{eq:block}. For fixed $K,m$ the error can therefore
tend to zero whenever $d-(K-1)q\to\infty$.
\end{remark}

\section{Assembly and the threshold}\label{sec:assembly}

\begin{proof}[Proof of Theorems~\ref{thm:finite} and~\ref{thm:law}]
The lower bound was proved in Section~\ref{sec:lower}. For the
upper bound, select the integer
\begin{equation}\label{eq:k}
 K=\left\lfloor\min\left\{K_0,\frac{q+d}{q+b_0}\right\}\right\rfloor .
\end{equation}
If $K\ge2$, then $b_m(K)\le b_0$ and $K(q+b_0)\le q+d$.
Hence~\eqref{eq:budget} holds. Partition $rK$ coordinates into $r$
disjoint sets of size $K$. On each set use Theorem~\ref{thm:block},
extending its vector and correction by zero to the other coordinates.
These tensors have disjoint supports. The remaining $N-rK$ diagonal
entries contribute exactly $N-rK$ to the squared error. Therefore
\begin{equation}\label{eq:assembled}
 E_N^2\le 1-\frac{K}{K_0}
     +\frac K{K_0}\big((1+1/K)^{m+1}-1\big)^2
 \le 1-\frac{K}{K_0}+\frac{B_m^2}{K_0}.
\end{equation}
If $K=0$ or $1$, the last bound follows by taking $R=G=0$.

To control the floor in~\eqref{eq:k}, use
\[
 \frac K{K_0}\ge
 \min\left\{1,\frac{\Gamma}{1+b_0/q}\right\}-\frac{1}{K_0}
 \ge \min\{1,\Gamma\}-\frac{b_0}{q}-\frac{1}{K_0}.
\]
Together with~\eqref{eq:assembled} this proves~\eqref{eq:finite}
for disjoint symmetric powers. The CP model lies between this class
and the prescribed unfolding model. Finally $b_0=O_m(\log K_0)$, so
both error terms in~\eqref{eq:finite} vanish in the stated regime.
The criterion for convergence to zero follows directly from
$(1-\Gamma)_+\to0$.
\end{proof}

\begin{remark}[Exact boundary]\label{rem:boundary}
For $r=1$ and $d=(N-1)q$, we have $\Gamma=1$ identically. The choice
in~\eqref{eq:k} gives $N-K\le 1+N b_m(N)/q$. Discarding this many
labels makes room for the rounding step. In particular, the fraction
discarded tends to zero when $q/\log N\to\infty$. In the CP and
symmetric models with $m\ge3$ the relative error at this boundary
exceeds $1/(2N)$ by the argument in Section~\ref{sec:scope}.
\end{remark}

\section{Consequences for a planar price}\label{sec:price}

This section explains the difference between vanishing error along a
whole sequence and vanishing price along a subsequence. The preceding
results do not require a pricing functional.

Fix distinct sites $s_1,\ldots,s_m$ in the plane, with set $S$.
Write $\Delta(S)$ for half the perimeter of the convex hull, using
the length for a segment. Let $\price$ be a nonnegative logarithmic
price on tensors at these sites, with $\price(0)=0$. We use just two
properties for the positive lower bound. Separate linear maps in the
modes, including contraction to scalars, cannot increase $\price$.
An identity of size $k$ supported on a pair of sites $s_p,s_h$ has
price $|s_p-s_h|\log k$. These are the local restriction and two-site
normalization properties relevant to the spectral setting of \cite{ATG}.
Up to the choice of base for the logarithm, the functionals of
\cite[Theorem~1.1]{ATG} have both properties. They assign $-\infty$
to the zero tensor. Using the value zero instead keeps monotonicity,
since those functionals are nonnegative on nonzero tensors.

Set $N=2^n$, with $r=o(N)$, and use the decomposition~\eqref{eq:decomp}.
For a fixed parameter sequence, put
\begin{equation}\label{eq:cost}
 C=\inf_{\eps_n\to0}\liminf_{n\to\infty}\frac{\price(Z_n)}{n}.
\end{equation}
The infimum ranges over sequences satisfying the CP rank bound.
Write $C_{(p)}$ for the variant with only the mode-$p$ unfolding
bound, and let $\Gamma_n$ denote the corresponding $\Gamma$.

\begin{cor}[Zero price]\label{cor:price}
Suppose $q/\log K_0\to\infty$. Then
\[
 C=0\quad\Longleftrightarrow\quad C_{(p)}=0
       \quad\Longleftrightarrow\quad \limsup_{n\to\infty}\Gamma_n\ge1 .
\]
If $\limsup_n\Gamma_n<1$, then
$C\ge\diam(S)$ and $C_{(p)}\ge\max_{h\ne p}|s_p-s_h|$.
\end{cor}
\begin{proof}
When $\limsup_n\Gamma_n\ge1$, choose an infinite subsequence along
which $(1-\Gamma_n)_+\to0$. On this subsequence use $Z=0$ and the
symmetric construction of Theorem~\ref{thm:law}. At every other
index take $Z=Y_N$ and $R=G=L=0$. The errors tend to zero along the
entire sequence and the price vanishes along the chosen subsequence.

If $\limsup_n\Gamma_n<1$, Proposition~\ref{prop:minor} gives
$\rank Z'\ge cN$ for all sufficiently large $n$, for some $c>0$.
Here $q\to\infty$ and $\eps_n\to0$. Under the CP bound we may retain
a pair realizing the diameter. A matrix of rank $a$ restricts by
linear maps on its two sides to $I_a$. Hence
\[
 \price(Z)\ge \diam(S)\log(cN)=n\diam(S)-O(1).
\]
Under the unfolding bound, retain mode $p$ and a site farthest from
$s_p$. Both distances are positive.
\end{proof}

\subsection{What is needed for the full price}

Assume also the flat diagonal normalization
$\price(Y_{2^n})=n\Delta(S)$. We state separately the additional lower
bound that would upgrade the diameter to the full price. For a fixed
mode $p$ the required hypothesis is
\begin{equation}\tag{H}\label{eq:H}
 \limsup_{n\to\infty}(\Gamma_n+n/q)<1
                 \quad\Longrightarrow\quad C_{(p)}\ge\Delta(S).
\end{equation}
This is a separate height estimate for the pricing functional. We
do not prove~\eqref{eq:H} here. There is a related result for the
pointwise supremum $\price_2$ over the planar functionals of
\cite{ATG}. If $R=0$ throughout, the corollary \emph{Lower bound per
copy} there gives $\liminf_n\price_2(Z_n)/n\ge\Delta(S)$. Indeed,
$Y_{2^n}$ is the $n$th tensor power of $Y_2$ up to relabelling,
and $Z_n$ is integral, so the denominator exponent in that
corollary is zero. This argument does not handle the additional
dyadic summand $R$ in~\eqref{eq:decomp}.

\begin{cor}[Conditional full price]\label{cor:conditional}
Assume the flat diagonal normalization and~\eqref{eq:H}.
If $q/n\to\infty$, then
\[
 C_{(p)}=C=
 \begin{cases}
  \Delta(S),&\limsup_n\Gamma_n<1,\\
  0,&\limsup_n\Gamma_n\ge1 .
 \end{cases}
\]
\end{cor}
\begin{proof}
Since $\log K_0\le n$, Corollary~\ref{cor:price} applies. In the
first case $n/q\to0$ makes~\eqref{eq:H} applicable, and
$C_{(p)}\le C\le\Delta(S)$ by taking $Z=Y_N$.
\end{proof}

For a unit equilateral triangle the distinction is quantitative.
The unconditional two-site argument gives $1$ on the positive side.
The conditional value is $3/2$. For collinear sites the diameter
already equals $\Delta(S)$, so the CP conclusion in that case follows
from the flat diagonal normalization alone and Corollary~\ref{cor:price}.

\section{Scope of the estimate}\label{sec:scope}

The gap in~\eqref{eq:finite} is
$O_m(q^{-2}+(\log K_0)/q+K_0^{-1})$. In particular the argument
leaves open the error law when $q$ is comparable to $\log K_0$.
The determinant of multiplication in Section~\ref{sec:round}
explains the scale $M^{1-1/K}$ but does not force the logarithmic
overhead in~\eqref{eq:budget}. A sharper choice of generators or
rounding targets could affect that overhead.

For $m\ge3$ and fixed $K\ge2$, the exact boundary $d=(K-1)q$
precludes arbitrarily small error for CP rank one. Indeed,
$q/(q+d)=1/K$, so a rank-one unfolding saturates the rank bound
of \cite[Theorem~6]{Pullagurla} at relative error at most $1/(2K)$.
That theorem forces rank at least $K$ on every other cut, whereas a
CP rank-one tensor has rank one on all cuts. Thus the relative
error exceeds $1/(2K)$. For $K=2$ and $d\ge1$,
\cite[Theorem~7]{PullagurlaCuts} gives a further restriction. If
the maximum entrywise error is $\delta<1/2$, then
$\delta(1+2\delta)\ge2^{q-d}$, so $d-q>\log(1/\delta)-1$.
Our construction spends extra bits in~\eqref{eq:budget}, giving
$q/(q+d)<1/K$. We do not know the optimal dependence of this
excess on $K$. For unrestricted matrices the example in
Section~\ref{sec:intro} already works at the exact boundary.

The size of the divisible correction also merits attention.
Remark~\ref{rem:reduced} bounds each entry of the symmetric power,
including its scalar, by $2^{-d}M^{m+1}$. This can be very large.
A substantially tighter bound on $G$, or an extension to several
overlapping shared labels, would require additional estimates.

\appendix
\section{An exact finite witness and the Lean companion}\label{sec:cert}

Take $(N,m,r,q,d)=(8,3,1,512,3584)$. Here $\Gamma=1$. The choice
$K=7$ satisfies~\eqref{eq:budget} since $b_3(7)=57$ and
$6\cdot512+7\cdot57=3471$. Use one seven-label block and extend its
vector by an eighth zero coordinate. The accompanying file
\texttt{examples/boundary.json} gives an integer scalar $a$ and vector
$v$ reduced to $[0,2^{4096})$. Reducing these parameters modulo
$2^{4096}$ leaves the symmetric power unchanged modulo $2^{512}$
after division by $2^{3584}$.

Write $D=2^{3584}$ and $M=2^{4096}$. For each ordered triple define
\[
 x_{ijk}=a v_iv_jv_k,\qquad y_{ijk}=D\,\bOne_{\{i=j=k\}},\qquad
 u_{ijk}=(x_{ijk}+M-y_{ijk})\bmod M.
\]
Let $h_{ijk}=\min(u_{ijk},M-u_{ijk})$ and
$S_l=\sum_{1\le i,j,k\le l}h_{ijk}^2$.
If $t=\lfloor(x_{ijk}+M-y_{ijk})/M\rfloor$, choose $g=1-t$ when
$u_{ijk}\le M-u_{ijk}$ and $g=-t$ otherwise. Then
$(x_{ijk}+Mg-y_{ijk})^2=h_{ijk}^2$. Thus $G_{ijk}=2^{512}g$ realizes
the squared relative error $\eps_l^2=S_l/(lD^2)$ on the first $l$
coordinates. Integer comparison gives
\begin{align*}
 0.014747233 &< \eps_7 < 0.014747234,\\
 0.353822406 &< \eps_8 < 0.353822408.
\end{align*}
Only the triple $(8,8,8)$ contributes to the difference between the two sums.
Thus $S_8-S_7=D^2$. In
particular $\eps_8^2=(1+7\eps_7^2)/8$. These explicit errors give
upper bounds on the respective finite optima.

\paragraph{Verification scope.}
The Lean 4.36.0 companion uses the standard library. It proves the
dyadic lifting step for~\eqref{eq:polynomial}, abstract ring identities
underlying~\eqref{eq:eigen} and the trace factorization, and the
integer exponent inequality in Proposition~\ref{prop:minor}.
It also proves the entrywise correction formula and checks the two
strict intervals and the omitted-coordinate identity by kernel
reduction. Its indices are zero-based. The order construction,
real embedding estimates, matrix norm arguments and passage to
the limit are proved in the text. The companion does not formalize
the full theorems or the pricing hypothesis~\eqref{eq:H}.

\paragraph{Reproduction.}
The companion, including \texttt{examples/boundary.json}, is available at
\begin{flushleft}\small
\url{https://github.com/zz4619/Low-rank-approximation-of-diagonal-tensors-modulo-powers-of-two}
\end{flushleft}
\noindent We used
\href{https://github.com/zz4619/Low-rank-approximation-of-diagonal-tensors-modulo-powers-of-two/tree/75119f467ed745171b6441b2863f74a1d72e071e}{commit \texttt{75119f4}}.
In that directory, \texttt{./check.sh} builds the modules,
reports the axioms of each checked statement and replays the compiled
proofs. A separate integer calculation reads the same certificate and
checks all $512$ entries. The certificate can be verified without
reconstructing the number field or approximating any of its roots.


\begingroup\small
\begin{thebibliography}{9}
\bibitem{Feng}
P.~Feng,
\emph{Arithmetic tensor geometry and the cost of sharing information},
\href{https://arxiv.org/abs/2612.21913v1}{arXiv:2612.21913v1},
14 December 2026.

\bibitem{Nilsson}
W.~Nilsson,
\emph{Rank with unrestricted divisible errors},
\href{https://certxiv.org/pdf/certxiv:2612.00081v1.pdf}{certXiv:2612.00081v1},
13 December 2026.
\href{https://github.com/WillyNilsson/math-extensions-certxiv-2026-12-13/commit/5d2521771bb4a36ae4b5aceb680910d4787dc94b}{Source snapshot}.

\bibitem{ATG}
OpenAI,
\emph{Arithmetic tensor geometry},
December 2026.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex}{Version at commit \texttt{0a7d702}}.
See Theorems~1.1 and~2.1 and the results on high precision, modular
approximation of shared labels and covering in number fields.
For the subsequent repository update see
\href{https://github.com/openai/math/tree/d8a83e9}{commit \texttt{d8a83e9}}.

\bibitem{Pullagurla}
A.~R.~Pullagurla,
\emph{The minimum flattening rank under a small error and a
2-adically divisible error: exact values in an error window, the
limiting law, and simultaneous attainment across cuts},
Zenodo, 13 December 2026.
\href{https://doi.org/10.5281/zenodo.25135691}{doi:10.5281/zenodo.25135691}.

\bibitem{PullagurlaRank}
A.~R.~Pullagurla,
\emph{Two-error ordinary tensor rank of $D_h(n)$ and
$\langle2,2,2\rangle$, composite-denominator simultaneous cuts,
Dedekind $\mathcal O_K$ Steinitz obstructions, and Ring-MPC /
modulo-ADC thresholds (computer-assisted)},
Zenodo, 14 December 2026.
\href{https://doi.org/10.5281/zenodo.25181257}{doi:10.5281/zenodo.25181257}.

\bibitem{PullagurlaCuts}
A.~R.~Pullagurla,
\emph{Simultaneous composite two-error tensor cuts via cyclotomic
companion factorization and exact beyond-flattening tensor and slice
rank bounds (computer-assisted, Lean 4 core verified)},
Zenodo, 14 December 2026.
\href{https://doi.org/10.5281/zenodo.25188615}{doi:10.5281/zenodo.25188615}.

\bibitem{TwoError}
\emph{Rank bounds with a norm error and a divisible error},
preprint with no named author, 13 December 2026.
\href{https://github.com/huangliangmengdie/two-error-rank-bounds/tree/3ae9e7e28a8e79adeea21da1dea2c2b0605bc261}{GitHub repository \texttt{huangliangmengdie/two-error-rank-bounds} at commit \texttt{3ae9e7e}}.
\end{thebibliography}
\endgroup
\end{document}